\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,xcolor,caption}
\usepackage[letterpaper,textwidth=5.7in,textheight=8.25in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A minimum 5-neighbor percolating set in the 8-cube},
  pdfsubject={Extremal combinatorics and bootstrap percolation}}
\newtheorem*{theorem}{Theorem}

\definecolor{seed}{HTML}{00685E}
\newcommand{\seed}{\textcolor{seed}{\textbf{0}}}
\title[A minimum 5-neighbor percolating set in the 8-cube]
  {A minimum 5-neighbor percolating set in the 8-cube}

\begin{document}
\begin{abstract}
We exhibit 61 vertices of the 8-cube that infect all 256 vertices in
18 rounds of 5-neighbor bootstrap percolation. This attains the lower
bound of Morrison and Noel and improves the upper bound of B\'erczi
and Wagner by one. All 61 vertices have Hamming weight 1, 3 or 5.
A polynomial dimension count gives the lower bound, and an explicit
infection-time table certifies the construction.
\end{abstract}
\maketitle

\section{The minimum}

The vertices of $Q_d$ are the binary strings of length $d$. Two vertices
are adjacent if they differ in exactly one coordinate. Starting with a
set $A_0$ of infected vertices, the $r$-neighbor process updates all
vertices simultaneously by
\[
  A_{t+1}=A_t\cup\{v:|N(v)\cap A_t|\ge r\},
\]
where $N(v)$ is the set of neighbors of $v$. We say that $A_0$
\emph{percolates} if some $A_t$ contains every vertex. Write $m(Q_d;r)$
for the minimum size of such a set.

For $d=8$ and $r=5$, the general lower bound of Morrison and
Noel~\cite[Theorem~1.3]{MN} on $m(Q_d;r)$ rounds up to 61.
B\'erczi and Wagner~\cite[Table~1]{BW} found a percolating set of size 62.

\begin{theorem}
We have $m(Q_8;5)=61$. A minimum set can be chosen to consist
entirely of vertices of odd Hamming weight.
\end{theorem}

\begin{proof}[Lower bound]
Following Hambardzumyan, Hatami and Qian~\cite{HHQ}, we assign each
vertex a polynomial of degree at most four so that the polynomials
at the ends of each edge in direction $i$ agree at $x=i$.
Identify a vertex with the set $S\subseteq\{1,\ldots,8\}$ of its
nonzero coordinates. For each $I\subseteq\{1,\ldots,8\}$ with
$|I|\le4$, choose a real polynomial $q_I$ of degree at most $4-|I|$.
Set
\[
  p_S(x)=\sum_{\substack{I\subseteq S\\|I|\le4}}
          q_I(x)\prod_{i\in I}(x-i).
\]
The agreement holds because every term present at only one endpoint
contains the factor $x-i$. Thus if
$p_S$ vanishes identically at every seed, it does so at every newly
infected vertex by induction. Indeed, five infected neighbors give
five distinct roots of a polynomial of degree at most four.

If the seeds percolate, all $p_S$ are then zero. This forces every
$q_I$ to be zero, since for a minimal $I$ with $q_I\ne0$ we would
have $p_I(x)=q_I(x)\prod_{i\in I}(x-i)\ne0$. Hence the linear map
from the family $(q_I)$ to the seed polynomials is injective. Counting
coefficients gives
\[
  5|A_0|\ \ge\ \sum_{j=0}^{4}(5-j)\binom8j
  =5+32+84+112+70=303.
\]
It follows that $|A_0|\ge\lceil303/5\rceil=61$.
\end{proof}

\newpage
\section{Construction inside a Hamming ball}

Let $B$ be the subgraph induced by the vertices of weight at most five.
It suffices to infect $B$ using only its own edges. Each vertex of
weight $k>5$ has $k$ neighbors of weight $k-1$, so the remaining
layers then fill in increasing order of weight.

The coefficient count above also explains how little freedom there is
in a construction inside $B$. Counting each edge at its heavier endpoint
gives
\[
 |B|=\sum_{j=0}^5\binom8j=219,\qquad
 |E(B)|=\sum_{j=1}^5j\binom8j=792.
\]
Thus $5|B|-|E(B)|=303$. With 61 seeds, the other 158 vertices
each need five edges to earlier vertices. These $790$ edges must
all be distinct, leaving only two edges to spare.

We therefore worked backwards. Deleting a vertex of current degree at
least five is safe because it can be infected once the remaining graph
is infected. We restricted the seeds to odd weights, so that no edge
would join two seeds. At each step we deleted an odd vertex of least
degree among those of degree at least five, breaking ties at random.

We immediately deleted every even vertex whose degree fell to five.
These deletions left all other even degrees unchanged, so
every surviving even vertex retained at least five odd neighbors.
Once 61 odd vertices remained, they could infect all remaining even
vertices in one round. Reversing the deletions then infects all of $B$.

\begin{table}[ht]
\centering
\caption{The 61 seeds. The integer $v$ denotes its eight-digit binary
expansion, with leading zeros.}
\label{tab:seeds}
\small
\begin{tabular}{@{}clc@{}}
\toprule
Weight & Vertices & Count\\
\midrule
1 & $2,4,8,128$ & 4\\
\addlinespace
3 & $7,11,19,21,22,35,41,42,44,49,50,52,56$ & 33\\
  & $69,73,74,76,81,97,98,100,133,140,146$ &\\
  & $152,161,168,176,193,194,196,208,224$ &\\
\addlinespace
5 & $31,47,93,103,115,121,122,124,143,155,158,167$ & 24\\
  & $174,181,182,185,199,203,206,214,217,233,242,244$ &\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Upper bound]
We check the set in Table~\ref{tab:seeds} directly on the full cube.
Let $T(v)$ be the entry in Table~\ref{tab:times} for vertex $v$.
The zeros are exactly the seeds. For each of the 195 positive entries,
the fifth smallest of the eight neighboring entries, counting ties,
is $T(v)-1$. For example, the neighbors of $32$ have labels
\[
 \begin{array}{c|rrrrrrrr}
 u    &0&33&34&36&40&48&96&160\\
 T(u) &3& 1& 1& 3& 1& 1& 3&  1
 \end{array}
\]
so $T(32)=2$. To see why this check suffices, assume
$A_t=\{v:T(v)\le t\}$. A vertex outside $A_t$ has at least five
neighbors in $A_t$ exactly when $T(v)-1\le t$. This proves the same identity at
$t+1$, and it holds at $t=0$ by construction. The largest entry is
18, attained at $239$ and $253$. Thus the 61 seeds infect the entire
cube in 18 rounds.
\end{proof}

\newpage
\section{Infection times}

Write $v=16a+b$ with $0\le a,b<16$. Its neighbors lie in the same
row or the same column. To find them, flip one of the four binary
digits of either index. For instance, the four indices adjacent to
$2$ are $0,3,6,10$.

\begin{table}[ht]
\centering
\caption{First infection round of $16a+b$ in $Q_8$. Bold zeros mark
the initial set.}
\label{tab:times}
\small
\renewcommand{\arraystretch}{1.17}
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}r@{\hspace{11pt}}*{16}{r}@{}}
\toprule
$a\backslash b$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15\\
\midrule
0 & 3 & 4 & \seed & 1 & \seed & 1 & 3 & \seed & \seed & 5 & 1 & \seed & 1 & 14 & 4 & 1\\
1 & 6 & 5 & 1 & \seed & 7 & \seed & \seed & 1 & 9 & 8 & 10 & 9 & 12 & 13 & 11 & \seed\\
2 & 2 & 1 & 1 & \seed & 3 & 10 & 6 & 1 & 1 & \seed & \seed & 1 & \seed & 15 & 5 & \seed\\
3 & 1 & \seed & \seed & 1 & \seed & 11 & 7 & 12 & \seed & 1 & 11 & 12 & 13 & 16 & 14 & 15\\
\addlinespace[3pt]
4 & 4 & 1 & 5 & 10 & 1 & \seed & 12 & 11 & 5 & \seed & \seed & 11 & \seed & 15 & 13 & 16\\
5 & 7 & \seed & 8 & 11 & 10 & 11 & 13 & 14 & 10 & 1 & 11 & 12 & 11 & \seed & 14 & 15\\
6 & 3 & \seed & \seed & 1 & \seed & 11 & 13 & \seed & 6 & 1 & 7 & 12 & 7 & 16 & 14 & 17\\
7 & 4 & 1 & 1 & \seed & 5 & 12 & 14 & 15 & 5 & \seed & \seed & 13 & \seed & 17 & 15 & 16\\
\addlinespace[3pt]
8 & \seed & 5 & 3 & 8 & 1 & \seed & 2 & 1 & 1 & 6 & 8 & 7 & \seed & 15 & 1 & \seed\\
9 & 1 & 8 & \seed & 9 & 8 & 9 & 1 & 10 & \seed & 7 & 9 & \seed & 13 & 14 & \seed & 11\\
10 & 1 & \seed & 8 & 9 & 8 & 9 & 7 & \seed & \seed & 1 & 9 & 10 & 9 & 16 & \seed & 11\\
11 & \seed & 1 & 1 & 10 & 1 & \seed & \seed & 11 & 1 & \seed & 12 & 13 & 14 & 17 & 15 & 16\\
\addlinespace[3pt]
12 & 1 & \seed & \seed & 9 & \seed & 1 & 1 & \seed & 10 & 1 & 9 & \seed & 11 & 16 & \seed & 17\\
13 & \seed & 9 & 1 & 12 & 9 & 12 & \seed & 13 & 11 & \seed & 12 & 13 & 14 & 15 & 15 & 16\\
14 & \seed & 1 & 9 & 10 & 9 & 12 & 14 & 13 & 11 & \seed & 12 & 13 & 12 & 17 & 15 & 18\\
15 & 1 & 10 & \seed & 11 & \seed & 13 & 15 & 14 & 12 & 11 & 13 & 14 & 15 & 18 & 16 & 17\\
\bottomrule
\end{tabular}
\end{table}

The table also locates the two spare edges in $B$. When we restrict
$T$ to $B$, vertex $157$ loses its earlier neighbor $159$ of weight
six. Of its five neighbors in $B$, only $141$ comes later, at time 15.
Raising $T(157)$ from 14 to 16 therefore transfers one earlier
neighbor from $141$, which had six, to $157$, which had four.
Only $40$ and $192$ now have six earlier neighbors in $B$.
Every other nonseed has exactly five.

\end{document}